\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm,thm-restate}
\usepackage{booktabs,tabularx,xcolor,tikz}
\definecolor{ink}{RGB}{18,59,115}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\vp}{\textup{\textsc{Vertex Planarization}}}
\newcommand{\rim}{\partial}
\newcommand{\boxproblem}[3]{%
  \begin{center}\fbox{\begin{minipage}{.96\linewidth}
  \smallskip\textsc{#1}\par\smallskip
  \begin{tabularx}{\linewidth}{@{}lX@{}}\textbf{Input}& #2\\
  \textbf{Task}& #3\end{tabularx}\smallskip
  \end{minipage}}\end{center}}
\title{A polynomial kernel for Vertex Planarization}
\author{Tomohiro Koana\thanks{Graduate School of Information Science and Technology, The University of Tokyo, Japan.\newline Email: \texttt{tomohiro.koana@gmail.com}.}
\and Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Tomohiro Koana and Soh Kumabe},
pdftitle={A polynomial kernel for Vertex Planarization}}
\begin{document}
\maketitle
\begin{abstract}
Jansen, Lokshtanov, and Saurabh gave a $2^{O(k\log k)}n$-time algorithm for \vp{} on $n$-vertex graphs with deletion budget $k$.
We give a deterministic polynomial kernel for \vp{}.
\end{abstract}

\noindent\textbf{AI use.}
GPT-6 Pro generated the original proof of Theorem~\ref{thm:main}.
Codex (GPT-6) simplified the proof and wrote this manuscript.

\section{Introduction}

\boxproblem{Vertex Planarization}
{A finite undirected graph $G$ and a nonnegative integer $k$.}
{Is there a set $S\subseteq V(G)$ of at most $k$ vertices such that $G-S$ is planar?}

Write $\tau(G)$ for the minimum number of vertices whose deletion makes $G$ planar.
We parameterize the problem by the deletion budget $k$.
A \emph{kernelization} maps $(G,k)$ in polynomial time to one instance $(G',k')$ of the same problem such that $\tau(G)\le k$ if and only if $\tau(G')\le k'$.
The encoding length of $(G',k')$ and the value of $k'$ must both be bounded by a function of $k$.
If a polynomial in $k$ suffices, we call the result a \emph{polynomial kernel}.
Graphs are explicit and budgets are binary.

\begin{restatable}{theorem}{mainresult}\label{thm:main}
\vp{} admits a deterministic polynomial kernel parameterized by the deletion budget $k$.
The output graph is simple and unweighted.
\end{restatable}

\paragraph{Previous results.}
For each fixed $k$, Marx and Schlotter~\cite{ms} gave a quadratic-time algorithm and Kawarabayashi~\cite{kaw} gave a linear-time algorithm.
Jansen, Lokshtanov, and Saurabh~\cite{jls} obtained a running time of $2^{O(k\log k)}n$ on $n$-vertex graphs.
Their algorithm already yields a kernel of size $2^{O(k\log k)}$.
Indeed, discard loops and duplicate edges, and decide $k\le 1$ by testing planarity after at most one deletion.
If $n\ge k^k$, the algorithm runs in polynomial time, so we can return a fixed yes or no instance.
If $n<k^k$, the adjacency matrix and budget together take $2^{O(k\log k)}$ bits.

By Wagner's theorem~\cite{wagner}, \vp{} asks for the deletion of at most $k$ vertices to exclude $K_5$ and $K_{3,3}$ as minors.
Fomin, Lokshtanov, Misra, and Saurabh~\cite{flms} gave a polynomial kernel for deletion to exclude a fixed finite family of minors containing a planar graph.
Neither $K_5$ nor $K_{3,3}$ is planar.
Giannopoulou, Jansen, Lokshtanov, and Saurabh~\cite[Section~6]{gjls} explicitly asked whether \vp{} admits a polynomial kernel.

With a supplied vertex cover $X$, Fomin, Jansen, and Pilipczuk~\cite[Corollary~1]{fjp} obtained a kernel with $O(|X|^5)$ vertices.
Jansen and Pieterse~\cite[Theorem~1]{jp} obtained a kernel of size polynomial in $|X|$ whenever $G-X$ has treedepth bounded by a fixed constant.
Neither bound gives a polynomial in $k$ alone.

For the deletion budget $k$ alone, Jansen and W{\l}odarczyk~\cite[Theorem~1.1]{jw} obtained a polynomial-size approximate kernel with approximation loss bounded by a factor of $510$. We use their reduction to polynomial treewidth, which already gives exact decision equivalence~\cite[Proposition~4.16]{jw}. The difficulty is to compress the remaining graph when even a single extra deletion could change the answer.

\paragraph{Idea of the proof.}
We cover the instance by a small graph and planar pieces with specified vertices called contacts. The choice of a planar piece can depend on which contacts survive. Cutting a piece open along a tree places the contacts on a circle, possibly with many occurrences of the same vertex. We must allow all embeddings after the occurrences are identified and the rest of the graph is attached.

We separate two questions about a disk with $b$ boundary occurrences.
\begin{enumerate}
\item Where should we allow deletions? We find $b^{O(1)}$ vertices to which deletions can be moved without increasing their number. A move may delete a boundary vertex.
\item Once the deletion sites have been fixed, how do we test planarity? We cut open the piece again, this time through all the sites. We encode the disk by polynomially many bits in its new boundary size, simultaneously for all choices of surviving sites.
\end{enumerate}
\Cref{sec:reduce} reduces the treatment of each planar piece to these two questions. Both arguments use an alternating form that detects nonplanarity. It permits us to compare disks by mapping vertices and faces of one into the other. In the first question the maps let us shorten the part of a solution that matters to the boundary. In the second they explain which local relations a compressed disk must retain.

Our geometric argument draws on the use of short subdisks and mountains in planar sparsification by Pilipczuk, Pilipczuk, Sankowski and van Leeuwen~\cite[Section~6]{ppsv} and Jansen, Pilipczuk and van Leeuwen~\cite[Sections~3--5]{jpv}. Here the paths we preserve can have many internal vertices at which the solution pays nothing. We give the details of the geometry, including how to enclose all possible approaches to a long path without knowing the solution.

\Cref{sec:parity} gives the planarity test. \Cref{sec:movement} shows why certain long paths are the only obstacle to moving deletions by recursion on shorter boundaries. \Cref{sec:arms,sec:enclose} locate their endpoints and \cref{sec:recursion} completes the recursion. Readers interested in how the local guarantees yield a single kernel can go from \cref{sec:two} directly to \cref{sec:kernel}.

\section{Reducing to disks}\label{sec:reduce}

A graph with \emph{contacts} has distinct named vertices, one per contact. Its other vertices are private. An exterior is an arbitrary graph on the same names and otherwise disjoint vertices. We take the union at equal names. A \emph{mask} specifies the names erased on both sides. We can always discard loops and duplicate edges when testing planarity. We use polynomial-time planar embedding and testing~\cite{bm}, the Jordan curve theorem, and Kuratowski's criterion~\cite{kur}. We work on the sphere when convenient.

\subsection{Constant interfaces}\label{sec:constant}

For a fixed number $r$ of contacts one can tabulate the planarity of all unions at a fixed mask using only exteriors with at most six private vertices. Indeed, in a nonplanar union take a subdivision of $K_5$ or $K_{3,3}$. Retain its exterior edges, choosing an owner for any common edge. Suppress the exterior-private degree-two vertices, keeping all surviving contacts. At most six other vertices remain. This gives a minor of the exterior, leaving all contacts distinct. Suppression preserves nonplanarity with the other part of the subdivision present, even if parallel edges arise, since subdivision and adding parallel copies preserve planarity. Add back unused contacts as isolated vertices in the test. Thus agreement on these tests implies agreement for every exterior by minor monotonicity.

For a planar piece we may also record, for every mask and every $i\le r$, all such test strings after at most $i$ private deletions. Enumerating the private deletions takes polynomial time for constant $r$. Search through finite simple planar pieces in increasing order of size for the first one with the same table. The input realizes its table, and only constantly many tables are possible. Thus the search terminates in a bounded number of steps depending only on $r$, with a constant-size representative. We can forbid edges between contacts if the input has none.

We will use this replacement where the contacts themselves are deletable. Up to $r$ private deletions transfer at the same mask by the table. For more than $r$, delete all remaining contacts instead and leave the new planar private part intact. The exterior only loses vertices. This works in both directions, including when the contacts are private to some larger piece.

\subsection{Bounding the radius}

Two vertices of a plane graph are one \emph{cofacial step} apart if they are distinct and incident with a common face. The radius below uses this distance. The next reduction uses nested cycles as in Jansen and W{\l}odarczyk~\cite[Lemma~6.17]{jw}. To preserve the exact budget, we keep a family of paths through the middle of the annulus and allow the solution to cut all of them.

\begin{lemma}\label{lem:radius}
Given a planar piece with $b$ contacts and a ceiling $k$, we can in polynomial time replace it by a planar piece with the same contacts. Each component has a contact and a drawing of cofacial radius $O((b+1)(k+1))$. For any exterior, mask and private budget at most $k$, the existence of private deletions making the union planar is unchanged.
\end{lemma}

\begin{proof}
Fix a drawing of a connected component and a vertex $x$. Let $d(v)$ be the cofacial distance from $x$ and let $d(f)$ be the minimum of $d(v)$ over vertices on $f$. At each incidence $d(f)\le d(v)\le d(f)+1$. Choose a farthest vertex $y$ at distance $D$. For $1\le j<D$ take the edges separating faces of value below $j$ from the rest. Both ends of each such edge have value $j$. These edges have even degree at every vertex by cyclic order. They separate $x$ from $y$, since all faces at $x$ are on one side of the cut and all at $y$ on the other. Decompose the edges into simple cycles. A generic arc from $x$ to $y$ crosses the edges oddly, so at least one cycle separates $x$ and $y$. Choosing one per level gives $D-1$ disjoint nested cycles, called rings, ordered with $x$ outside.

Discard rings containing contacts and split at contacts between rings. This leaves at most $b+1$ runs, each with no contact on or between its rings. We give two reductions for long runs.

\paragraph{Two drawing facts.}
A crossing of a closed annulus joins its two boundary rings within the annulus. It can be trimmed to meet them only at its ends. Suppose an annulus contains a third ring between its boundaries and has three vertex-disjoint crossings, called rails. A path between the boundary rings otherwise disjoint from this configuration, including its edges, makes the graph nonplanar.

Indeed, the trimmed rails cut the annulus into three sectors. Within each sector the middle ring has a subpath joining the two rails with interior off the rails. To see this, a transverse arc in the open sector between the boundary intervals meets the middle ring oddly. Each portion returning to the same rail meets the arc evenly, as is seen by closing along the rail. This also handles shared edges of rails and ring. Contract the boundary rings and, separately, the interior of each rail, which is nonempty. Shortening the three joining paths gives a triangle on the rail vertices, each adjacent to both boundary vertices. The additional path completes a $K_5$ minor.

For the second fact, let $J$ be drawn in a disk with boundary cycle $L$. An intact cycle in the interior separates $L$ from all contacts, at which we add an arbitrary graph. If this union is planar, it can still be drawn on one side of $L$. In fact, at most one component of $J-L$ adjacent to $L$ contains a contact, since each such component must contain the separating cycle. Only this component, with its edges to $L$, can be enlarged among the parts attached to $L$, and its attachments stay the same. In any planar drawing the enlarged component lies on one side of $L$. In the original component choose a tree connecting its attachments as leaves, with interior off $L$. A thin disk about the tree, tapered to its leaves, meets the attachments in their order on $L$ up to reversal, by disjointness of the short arcs between the two boundaries. Redraw the enlarged component in this disk. A single attachment uses a free sector, and unattached components fit in spare disks.

In particular, cut along two intact rings $L,R$ with a further intact ring on each far side between the cut and any contacts there. Denote the middle annulus by $I$ and the rest, including the exterior, by $F$, keeping the cut rings in both. If $F$ is planar and $I$ has its original drawing up to deletions, their union is planar whenever one part has no crossing between $L$ and $R$.
If $F$ has none, use the second fact at each ring and place the separate parts of $F$ on the two empty sides of the drawn annulus. If $I$ has none, first draw $F$ on one side of $L$ and insert all parts of $I$ attached there, including chords, on the free side. Now apply the second fact at $R$ to this enlarged graph. The inserted material has no contact with the original far side of $R$. This frees a side for the parts at $R$. Add unattached components last.

\paragraph{Many crossings.}
Use $s=8(k+1)+1$ consecutive rings of a run. Let $W$ be the band of the middle $2k+3$ rings, including its boundary rings. On each side there remain $k+1$ disjoint triples of consecutive rings. Compute the maximum number of vertex-disjoint crossings of the entire $s$-ring annulus. Here and below ordinary integral flow with split vertices of capacity one, including the endpoints, gives both a maximum family and an equal-size vertex cut.

Suppose this number is at least three. In $W$ alone choose a maximum family of disjoint crossings. Their union is a forest, so we may delete an edge $e$ on the middle ring outside that forest. We prove the reverse implication for this deletion, the forward one being immediate.

Fix a successful solution after removing $e$, with at most $k$ private deletions. On each side of $W$ there is a triple whose entire closed annulus is untouched. Take its ring nearest $W$ for the cut, giving $L,R$. The other rings supply the separation needed for reassembly. Both triples have three rails, by trimming crossings of the entire annulus. The middle $I-e$ and the exterior part $F$ cannot both have surviving crossings. Indeed, follow a crossing of $F$ from $R$ toward $L$, trimmed at both ends. Before it reaches $L$ it must enter the far side of the triple at $L$ via a contact, since the two sides are disconnected in the original graph outside $I$. Stop at its first visit to that triple's far ring. Together with a crossing of $I-e$ and a portion of $R$ this gives the forbidden extra path for that triple, after trimming. This contradicts planarity.

If $F$ has no crossing, restore $e$ by reassembly. Otherwise $I-e$ has no crossing. If every chosen crossing of $W$ was hit, replace the deletions in $W$ by a minimum crossing cut of the original $W$. The cost does not increase, and the restored middle cannot cross. If some chosen path survived, the restored middle still cannot cross. Indeed, among the $k+1$ rings of $W$ strictly on each side of the middle ring there is an intact one on each side. A crossing using $e$ could follow its initial and final portions to these intact rings and use them to switch to the surviving path between the rings, avoiding $e$. This would already give a crossing in $I-e$. In both cases reassembly finishes the proof.

\paragraph{Few crossings.}
Try the preceding reduction on the first and last $s$ rings of each sufficiently long run. If both fail and a ring lies strictly between the two bands, take the two crossing cuts of size at most two in these bands. After deleting the cuts, all intervening rings lie in one component. Indeed two successive rings are joined within their closed annulus by trimming a path in the original connected component. This component has no contact, as reaching one would cross a cut band. Its only neighbors are among the at most four cut vertices. Apply the constant-interface replacement of \cref{sec:constant}, keeping edges within the cut on the outside. The cut vertices may be charged as private deletions. The empty mask with zero deletions preserves planarity of the piece itself. Perform the replacement if it decreases the number of vertices. Otherwise the intervening rings contain only constantly many vertices in total.

Discard components with no contact and restart after each reduction, embedding afresh. The pair of vertex and edge counts decreases lexicographically, so there are polynomially many steps in simple graphs. We compare $s$ with the available length before constructing bands. On termination each run has at most $2s+O(1)$ rings. Counting also the at most $b$ discarded rings proves the radius bound.
\end{proof}

\subsection{The two disk statements}\label{sec:two}

A \emph{disk} is a graph embedded in a closed disk, meeting the boundary circle precisely in a cyclic list of distinct vertices called \emph{ports}. All open edges lie in the interior. We assign names to the ports, allowing repetitions. A graph can be assembled from disjoint disks by identifying equally named ports and adding a graph of \emph{loose edges} on the names and any other exterior vertices. Distinct ports joined by an edge have different names, as will always hold in our application. A port may be \emph{erased} individually, dropping its incident edges before identification. Erasing a name erases all its ports and deletes its loose incidences. We retain isolated placeholders when convenient.

The following lemmas are the main work of the paper. Both algorithms are deterministic and polynomial in their explicit inputs. A component without ports can be restored intact as a separate planar graph, so we may omit it. Before applying either lemma we may give each connected component a separate disk with its own subsequence of ports.

\begin{lemma}\label{lem:static}
For a connected disk with $b\ge 1$ ports we can compute data of size $(b+1)^{O(1)}$. From these data for each disk, the name assignments, the erased ports and the loose graph, we can test planarity of the assembled graph in polynomial time in this description.
\end{lemma}

\begin{lemma}\label{lem:move}
For a connected disk with $b\ge 1$ ports we can mark $(b+1)^{O(1)}$ vertices including the ports, independently of their names. Suppose private deletions and individual port erasures in this disk give a planar assembly with arbitrary fixed material outside the disk. We can retain all the erasures, possibly erase more ports, and restrict private deletions to marked vertices, keeping planarity. The sum of private deletions and erased port occurrences does not increase.
\end{lemma}

The difference in cost accounting at a repeated name is useful. Start by erasing every occurrence of a deleted name. All these erasures cancel in the comparison of costs in \cref{lem:move}. After the move, delete each newly affected name everywhere. This costs at most the number of new erasures, and the assembled graph only loses edges and vertices. We can therefore process several disks successively with ordinary unit costs.

\begin{lemma}\label{lem:piece}
For a planar piece with $b$ contacts we can compute data of size $(b+k+1)^{O(1)}$ in polynomial time with the following properties.
\begin{enumerate}
\item The data describe an assembly with the same contacts and polynomially many selectable private names, with planarity testable as in \cref{lem:static} after arbitrary deletions among these and the contacts.
\item At any fixed contact mask, if a selection of at most $k$ private names makes the assembly planar with an exterior, the original piece works in that exterior at the same mask with at most as many private deletions.
\item Conversely, given a planar union after deletions with at most $k$ private deletions, we can use the assembly with selectable deletions instead, possibly deleting further contacts. The total cost does not increase and exterior-private decisions stay fixed.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply \cref{lem:radius}. In each resulting component draw a tree through its contacts using edges of the vertex-face incidence graph, with a point inside each face joined to the vertices at its corners. These arcs can be drawn disjointly except for common endpoints. A tree through any $a$ specified vertices uses $O(a(D+1))$ edges at radius $D$, by taking paths to a center and a spanning tree. Give a lone vertex a pendant arc if necessary.

A thin closed neighborhood of the tree is a disk, by adding its leaf strips in succession. Cut it out of the sphere. At each original vertex $v$ on the tree, split the ends of the original edges by the sectors between consecutive tree edges. Terminate each sector in one port of the complementary disk, including empty sectors, and give these ports the name $v$. The cyclic order is read off by walking around the tree. There are at most twice as many ports as tree edges, and identification restores the graph exactly.

For the first cut use the contacts as the specified vertices. Keep all original tree vertices and all marks of \cref{lem:move} in the split components, interpreting ports by their original names. The resulting set $Q$ has size polynomial in $b+k+1$. By the preceding cost comparison any solution can be moved into $Q$ at no increase, retaining all old contact deletions. A deletion at an additional contact is enforced in the exterior too.

Return to the original drawing of the radius-reduced piece. Make a fresh cut through $Q$ by the same construction. All original vertices on this second tree get names, and we may allow every private one of them as a deletion site. Apply \cref{lem:static} to the resulting disks, storing the name lists. The second cut has polynomial size because we use the radius of the uncut piece. At a fixed mask every selection here is an actual deletion set in that piece. Thus \cref{lem:radius} gives the second assertion and the first cut gives the third. All size bounds follow since each component contains a contact.
\end{proof}

\section{Recognizing a planar assembly}\label{sec:parity}

We prove \cref{lem:static} and derive the comparison rule used in \cref{lem:move}. Throughout this section arithmetic is over $\F$. An alternating bilinear form is symmetric in this field and vanishes on the diagonal.

\subsection{Crossing parity}

In the vector space with basis the edges of a loopless graph $J$, let $s_v$ be the sum of the edges incident with $v$. Consider alternating forms $a$ such that
\begin{equation}\label{eq:star}
  a(s_v,e)=0 \text{ for all }v,e,\qquad
  a(e,h)=0 \text{ if }e,h\text{ share an endpoint}.
\end{equation}
For a general-position drawing let the value of $a$ be the sum of $a(e,h)$ over crossings, counted with multiplicity. We recall the parity argument underlying the criterion of Tutte~\cite{tutte}.

\begin{lemma}\label{lem:odd}
A graph is nonplanar if and only if such a form has value one in a given drawing.
\end{lemma}
\begin{proof}
The value is drawing-independent. Match vertex positions first by homeomorphisms, moving one point at a time along arcs avoiding the others, using intermediate positions if necessary. Rerouting one edge $e$ changes crossings with each independent edge by the parity with which it meets the closed chain of the two routes. This parity is the sum of the inside indicators at its endpoints, splitting the chain into simple polygons and adding their indicators. By \eqref{eq:star} the coefficient sum at each vertex vanishes, and edges incident with $e$ contribute nothing. Hence planar graphs have value zero for every form.

Otherwise take a Kuratowski subdivision. Give coefficient one to two edges lying on paths of independent pattern edges and zero to every other pair. Internal vertices on a path contribute twice to a star. At a branch vertex away from a fixed pattern edge there are exactly two incident pattern edges independent of it in either $K_5$ or $K_{3,3}$. Thus \eqref{eq:star} holds. Draw $K_5$ in convex position, or $K_{3,3}$ between two lines with the parts on opposite lines. The respective crossing counts are $\binom54$ and $\binom32^2$, both odd. Place subdivisions along the edges and add all remaining edges arbitrarily.
\end{proof}

\subsection{One matrix on face symbols}

Consider a disk after any private deletions and port erasures, retaining every erased port as an isolated point. Cap it by a hub on the other side of its circle with one spoke to each port in order. Its faces correspond to the regions of the disk. Write $w_i$ for the face at the gap from port $i$ to port $i+1$, with cyclic indices. These \emph{gap faces} may repeat. Say that faces \emph{meet} if they coincide or have a common incident vertex other than the hub.

Use independent basis symbols for all the faces of all disks and all the loose edges. Let $W$ be spanned by loose edges and sums of two faces of the same disk. An ordinary disk edge has vector $f+g$ for the faces on its sides. The total at port $i$ is
$t_i=w_{i-1}+w_i$. Indeed, including its spoke makes the incident sum zero by cyclic order. For an exterior vertex or name $v$ let $r_v$ sum its loose edges and all $t_i$ at occurrences of $v$. The list $L_v$ consists of the loose edges at $v$ and the vectors $f+w_i$ for every port $i$ of $v$ and every face $f$ incident there. An erased port contributes only zero.

To evaluate a form, draw the disks in disjoint intervals along a circle, the ports of each in order, using small disjoint caps just inside the circle. Place a separate point for each name and other exterior vertex on the circle. In the complementary disk draw chords from each port to its name and for the loose edges. Each port chord represents a bundle of the edges incident there. When all ports with a name are erased, we can leave an isolated copy of that name if it has no other incidence. Perturb chords at common ends without crossings there, respecting the order of each bundle. Count a chord crossing by the form on the two corresponding vectors, $t_i$ or loose edges. Equivalently sum over alternating endpoints in the circular order. This computes an ordinary drawing value since crossings of two bundles contribute bilinearly, and edges incident at a common vertex have coefficient zero. A self-crossing also has coefficient zero. The closed-chain argument in \cref{lem:odd} allows polygonal routes with self-crossings.

\begin{lemma}\label{lem:matrix}
The assembly is nonplanar if and only if an alternating form $B$ on the full space of symbols has chord value one and satisfies
\begin{align}
 B(r_v,W)&=0 &&\text{for each name or exterior vertex }v,\label{eq:rel}\\
 B(L_v,L_v)&=0 &&\text{on every pair of list entries at }v,\label{eq:inc}\\
 B(f,g)&=0 &&\text{whenever }f,g\text{ meet}.\label{eq:meet}
\end{align}
\end{lemma}
\begin{proof}
In each capped disk the map sending edges to the sum of their sides has image the even face space by dual connectivity. Its kernel is the span of the vertex stars. Indeed these map to zero, and their rank is the vertex count minus the component count, by the description of a star sum as a cut. Euler's formula gives equality of dimensions, including for disconnected drawings. Each spoke can be eliminated by its port star and the hub star is redundant. Hence ordinary edges span the even face space with just the private stars as relations.

At any nonhub vertex the span of the ordinary incident edge vectors consists of all differences of incident faces, by following consecutive corners. At a port we can follow the order without crossing the spoke. Thus the list at an identified name spans precisely its incident vectors. Pulling a form satisfying \eqref{eq:rel}--\eqref{eq:meet} back along the edge vectors gives an edge form satisfying \eqref{eq:star}, with the claimed value. Thus an odd value certifies nonplanarity by \cref{lem:odd}.

Conversely, for a nonplanar assembly take an odd edge form as in \cref{lem:odd}. By the kernel description it induces a form $a$ on $W$, satisfying \eqref{eq:rel} and \eqref{eq:inc}. We extend it to get \eqref{eq:meet}. In each disk choose a reference face $h$, write $x_f=f+h$, and assign to each capped edge of sides $f,g$ the scalar $a(x_f,x_g)$. At any nonhub vertex choose one incident face $u$. For any two incident faces $f,g$ we have
\[
 a(x_f,x_g)=a(x_f,x_u)+a(x_u,x_g)
\]
because the differences from $u$ lie in the incident span. The scalars therefore telescope to zero around the vertex, and hence also around the hub by summing all other stars. By the same kernel description they define a linear functional $z$ on the disk's even face space. Extend by $B(h,x)=z(x)$ on that space, taking all other new basis pairings zero. This gives $B(f,g)=0$ across each capped edge. The displayed identity, equally valid for $B$ on incident faces, now gives zero at every meeting. The extension leaves the chord value unchanged.
\end{proof}

The distinction in \eqref{eq:rel} matters. We test against differences in a disk, so $B(r_v,f)$ need only be constant over its faces. All equations, including a prescribed value one, are linear in the unknown matrix entries.

\subsection{The part of the incidence graph that matters}\label{sec:transfer}

In an undeleted disk form the plane bipartite incidence graph with red vertices for graph vertices and blue vertices for faces of the capped disk. Join a red to each blue at its corners, using the disk side only at a port. Multiple incidences can be reduced to a single edge. The hub is absent. After deleting or erasing reds, called \emph{paid} reds, the new faces are the classes of blues connected through paid reds. All remaining reds are \emph{free}. Indeed the corners at a paid red merge and a passage across any deleted edge can be taken via its paid endpoint. At an erased port the isolated placeholder has just the resulting sector. At every free red the incident classes are inherited. Meetings therefore occur by equality or through a free red.

Call a class \emph{active} if it contains a gap or is incident with a free port. The following consequence will also permit subgraphs of the incidence graph. In these subgraphs keep every port with its two gap incidences, allowing coincident gaps. Interpret classes, meetings, lists and tests by the same formulas, even if there is no underlying disk drawing. At erased ports the two gap classes coincide.

\begin{lemma}\label{lem:pull}
Consider two such descriptions on the same ordered ports with the same names, the second retaining all erasures of the first. Suppose the classes of the first can be mapped to classes of the second so that
\begin{enumerate}
\item each gap goes to the corresponding gap,
\item the classes at each originally free port go to classes incident there, or to its merged gap class if it becomes erased, and
\item every meeting involving an active class goes to a meeting.
\end{enumerate}
An odd form for the second description in any assembly gives an odd form for the first in the same exterior.
\end{lemma}
\begin{proof}
Pull the matrix back along the class map, leaving other symbols fixed. A generator of $W$ goes to a generator or zero. Each port total maps to the new total and each list entry maps to a list entry or zero. Hence \eqref{eq:rel}, \eqref{eq:inc} and the odd value hold. Set the entries between two inactive classes in this disk to zero. This changes none of these tests since neither symbol is a gap or appears at a port. The last hypothesis now gives \eqref{eq:meet}.
\end{proof}

For \cref{lem:static}, only port erasures are allowed. Keep the subgraph induced by vertices at distance at most three from the ports and gap blues. Every merger occurs at a port. All active classes are represented with all their constituent blues at distance at most one. Every red and blue needed for a meeting with such a class lies within distance three. Thus restriction preserves \eqref{eq:rel}--\eqref{eq:meet} and the value. In the other direction map missing blues to a fixed gap, using \cref{lem:pull}. The truncation is exact.

\subsection{A bounded interface for each part of the truncation}

A tree decomposition consists of bags indexed by the nodes of a tree. Every vertex occurs in a nonempty connected subtree of bags, its \emph{trace}, and every edge has both ends together in some bag. The width is the largest bag size minus one.

The truncation has a tree decomposition of constant width. To see this, join a new vertex outside the disk to every port and gap blue. Use the gap sectors for the latter edges. The resulting connected plane graph has radius at most four about the new vertex. Add a center in each face joined to every corner, allowing parallel edges. This gives triangular faces and a spanning tree of depth at most five by shortest paths. Tiny graphs can be handled in one bag. The dual edges complementary to the tree form a tree, since a disconnection would give a nonempty even boundary in the primal tree, and Euler's formula gives the edge count. At each triangle take the three root paths of its vertices as a bag. They cover all edges. The faces whose bags contain $v$ are those incident with the descendant subtree rooted at $v$. Walk around a thin neighborhood of that subtree. This visits all its incident faces, crossing only nontree edges except for at most one parent edge. Cutting the walk there proves trace connectivity. Restrict these bags of size at most 18 to the truncation.

Root the bag tree. Select the root and one bag per port and per gap, then close under lowest common ancestors. There are $O(b)$ selected nodes, since every added branching node has at least two children in the tree on selected nodes. Call the vertices of the selected bags \emph{explicit}. Each remaining tree component has at most two adjacent selected nodes, since two downward ones would have their common ancestor in the component. Group components with the same adjacent nodes. There are $O(b)$ groups, since two adjacent selected nodes of a group are parent and child in the tree on selected nodes.

Every nonexplicit vertex has its trace in one such group. These vertices form a \emph{patch} whose interface is the union of the at most two adjacent selected bags. Every explicit neighbor belongs to the interface by trace connectivity. No edge goes between patches. Store the explicit graph. Within a patch call the nonexplicit vertices private for the duration of the construction. In particular all ports and gap blues are explicit.

\subsection{Sampling colorings of a patch}

Private reds can never be erased in the static test. Their only role is to record which pairs of blues meet through such a red. Call this relation $R$, including pairs of explicit blues, and add reflexive pairs. For each private blue $f$ define its \emph{type} by its explicit red neighbors and the explicit blues related to it by $R$. The type records every port incidence, so after any erasures it determines whether $f$ merges with a gap, and with which one. A private blue which does not merge stays a singleton.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.05, every node/.style={font=\small},line join=round]
\draw[gray,dashed] (0,0) circle (2);
\coordinate (x) at (-2,0); \coordinate (y) at (2,0);
\coordinate (u) at (0,2); \coordinate (v) at (0,-2);
\coordinate (a) at (-.98,.1); \coordinate (b) at (.98,.1);
\coordinate (c) at (0,-.92); \coordinate (d) at (0,1.04);
\fill[ink!13] (u)--(a)--(d)--(b)--cycle;
\draw (x)--(u)--(y)--(v)--cycle (x)--(a)--(u)--(b)--(y)
(v)--(c) (a)--(c)--(b)--(d)--cycle;
\draw[ink,very thick] (u)--(d);
\foreach \z/\pos in {x/left,y/right,u/above,v/below,a/above left,b/above right,c/left,d/below}
{\fill (\z) circle (2pt) node[\pos] {$\z$};}
\begin{scope}[xshift=6.8cm,yshift=-.35cm]
\coordinate (a) at (-2,0); \coordinate (x) at (-.95,1.08);
\coordinate (y) at (.95,1.08); \coordinate (b) at (2,0);
\coordinate (c) at (0,-1.28); \coordinate (d) at (0,0);
\coordinate (w) at (0,2.8);
\draw (a)--(x)--(y)--(b)--(c)--cycle (a)--(d)--(b)
(x)--(w)--(y) (a)--(w)--(b);
\draw (w) .. controls (-3.65,2.6) and (-3.65,-2.15) .. (c);
\foreach \z/\pos in {x/below right,y/below left,a/left,b/right,c/below,d/below,w/above}
{\fill (\z) circle (2pt) node[\pos] {$\z$};}
\end{scope}
\end{tikzpicture}
\caption{Identifying $u,v$ as $w$ and adding $xy$ gives a nonplanar graph. The drawing on the right omits the blue edge $ud$ and suppresses parallel copies.}\label{fig:faces}
\end{figure}

Port incidences and meetings with gaps alone do not suffice. In \cref{fig:faces} the two shaded triangles have the same port $u$ and neither meets a gap through an interior vertex. Merging their face symbols, taking the union of incidences and meetings, has the effect of deleting $ud$. After the indicated identification and addition, contracting $xy$ gives a $K_{3,3}$ subgraph with parts $\{w,a,b\}$ and $\{xy,c,d\}$. Without $ud$ the graph is planar.

Let $I$ be the ports in the interface of a patch. We use colors in $\F^I$. A colored type is a type together with a color. There are constantly many colored types. For every subset of allowed colored types and every symmetric relation on them containing the diagonal, find one coloring of the private blues, if any, obeying the allowed types and mapping every private-private pair of $R$ into the relation.

This is a constant-domain problem on the bounded-width graph. Give each private red as label a set of pairwise compatible colored types. Require the colored type of each adjacent private blue to belong to this set. This is equivalent, since the neighbors form a clique of meetings. Restrict the tree decomposition to the private vertices. At each bag keep the assignments satisfying the unary and edge tests there which agree on the overlaps with some retained assignment in each child. Trace connectivity proves the recurrence by induction, and tracing back gives a sample. All choices take polynomial time.

Group the private blues by type and by the vector of their colors in all the samples. There are constantly many groups per patch. Keep one symbol per group, its type, and the image of $R$ on the groups and explicit blues, recording a pair whenever any representatives are related. This completes the data. Merge symbols at erased ports and read meetings through explicit reds and the stored relations. Solve the linear system of \cref{lem:matrix} on these symbols, using the chord value computed from the original port lists.

\begin{proof}[Proof of \cref{lem:static}]
Mergers among gaps are unchanged, since all members of a group have identical port incidences. A matrix for the compressed system expands by repeating rows and corresponding columns. Equations \eqref{eq:rel}--\eqref{eq:meet} and the value are preserved. We prove the converse.

Fix a full solution $B$ of value one. In each patch color a private blue $f$ which stays a singleton by
$z_f(i)=B(f,w_i)$ for $i\in I$, interpreting gaps after mergers. Give a merged blue a dummy zero color. Allow all colored types that occur and all colored pairs that occur on $R$, including reflexive pairs. The sample for this choice gives a common color to each group. For each singleton-type group choose a private blue of its type with this sampled color in the \emph{original} coloring. Such a representative exists by the allowed types, though it may belong to a different group.

Restrict the form along these choices, keeping explicit symbols, merged gaps and loose edges fixed. This preserves \eqref{eq:rel}, \eqref{eq:inc} and the value, since port incidences are uniform on types. Meetings through explicit reds and those with explicit blues through private reds are also respected by type. There remain meetings in $R$ between groups within a patch.
\begin{itemize}
\item If both groups merge with gaps, the meeting was already realized at these gaps. If just one merges, say with $w_j$ through erased port $j$, the required entry is $z_f(j)$ for the other group. It vanishes because the sampled colored pair occurred on an original meeting.
\item Suppose both groups stay singletons $f,g$. If they share a name at free ports $i,j$, respectively, then \eqref{eq:inc} gives
\begin{equation}\label{eq:colors}
 B(f,g)=z_f(j)+z_g(i)+B(w_i,w_j).
\end{equation}
The right side of \eqref{eq:colors} vanishes by the same allowed-pair argument. This includes pairs realized by identical representatives and tests between different ports of one name.
\item If they share no name, we can set their mutual entry to zero. This affects no other condition, since neither symbol is a gap and no incident list contains both.
\end{itemize}
These changes preserve alternation and satisfy every required meeting. Thus an odd form exists exactly when the compressed system accepts it. There are $O(b)$ patches with constant-size interfaces and summaries, and $O(b)$ explicit vertices. Storing the relations and solving the joint system take polynomial space in the description and polynomial time. This proves the lemma.
\end{proof}

\section{Moving deletions in a disk}\label{sec:movement}

We now prove \cref{lem:move}. The algorithm sees a disk and marks vertices. The proof follows a solution that is unknown to the algorithm. These viewpoints will be kept separate. We count path and cycle lengths in edges. Fix
\begin{equation}\label{eq:constants}
 \eta=10^{-5},\quad \delta=\eta/2000,\quad
 \theta=1-\delta/2,\quad \rho=0.249,\quad p_0=10^{20}.
\end{equation}
Only the existence of an absolute polynomial bound will matter.

Here is the plan. Represent a solution inside the incidence graph $\Gamma$ by a smaller graph $K$ that records the face mergers and meetings needed by the exterior. The algorithm first looks in $\Gamma$ for short cycles covering the whole disk. If it succeeds, we can recurse inside them. Otherwise two things happen.
\begin{itemize}
\item The graph $K$ maps to a cycle almost as long as the boundary. The map forces all high-degree vertices of a minimal $K$ to stay close to the boundary.
\item We can find a point $f_*$ in a face of $\Gamma$ such that every short boundary-to-boundary walk closed by the shorter boundary arc surrounds $f_*$ evenly.
\end{itemize}
The algorithm will surround $f_*$ by a cycle $Z$ of length $O(p)$, where $p$ is the boundary length in the incidence graph. The only parts of $K$ that can go deep into this region are paths of degree-two vertices. Once we know their ends lie outside or on $Z$, we can replace the portions inside by shortest paths between vertices of $Z$. We mark all these possibilities and recurse only on the outside.

\subsection{A minimal witness}\label{sec:witness}

Let $p=2b$. For $p<p_0$ enumerate the partitions of the ports into names, the erasure sets, and private deletions of cardinality at most $b$. For each partition and erasure set, identify equal names after erasure and use the static tests of \cref{sec:constant} on the resulting graph with names. For every realized test string mark one minimum private deletion set giving that string. There are constantly many such sets. This works in every exterior, since after identification we are comparing ordinary graphs. For any $p$, if the total cost is at least $b$, erasing every port and restoring the planar private part works. Always mark the ports.

Suppose henceforth that $p\ge p_0$. Draw the red-blue incidence graph $\Gamma$ of the connected disk as in \cref{sec:transfer}. The gap faces are distinct. An arc within one face between different gaps would separate two nonempty sets of ports of the connected graph. Retain the two extreme incidences at each gap, joining its blue vertex to the flanking ports. They form a simple cycle $C$ of length $p$, called the rim. Keep these edges when suppressing duplicate incidences. Every other vertex and open edge of $\Gamma$ lies inside $C$, and the original open graph edges lie inside as well. An edge of the original graph gives its endpoints a common face, so $\Gamma$ is connected.

A simple cycle of $\Gamma$ bounds a disk whose boundary meets the original drawing precisely at its red vertices. Take the original edges inside and include all boundary reds as ports, even unused ones. These will be the recursive instances. We rebuild their incidence graphs from the actual drawings.

Fix a successful solution of total cost less than $b$. We next encode what must survive a change of solution. In the full incidence graph with this payment, retain all free reds having a path to the rim with all internal reds paid. We call such a path an \emph{anchor path}, allowing length zero at the rim. Retain all blue classes incident to these reds or containing a gap, including all paid reds in such classes, and their incidences to the retained free reds. Keep $C$. This is connected, since all anchor paths of retained free reds can be retained, and each retained class touches the rim or such a red. It includes all active classes. If a meeting with an active class is witnessed by a free red, that red has an anchor path through the class to a gap or a free port. Thus the map forgetting the omitted classes by sending them to an arbitrary gap meets \cref{lem:pull}.

A \emph{witness} is a connected subgraph $K$ of $\Gamma$ containing $C$, with a paid set $D$ of reds, in which every free red has an anchor path. Contract the paid reds with their neighboring blues as before. We allow the following maps between these contracted graphs.
\begin{itemize}
\item Each blue class goes to a blue class. A free red goes to a free red preserving its incidences, or to a class to which all its incident classes also go.
\item The image at each rim vertex is prescribed by that same vertex in the new graph, after contraction. A paid rim red must stay paid.
\end{itemize}
These maps compose and preserve all meetings in the contracted graph. For instance, if a free red is sent to a class, every pair of classes meeting at it becomes equal. Thus \cref{lem:pull} applies. They include maps induced by bipartition-preserving graph homomorphisms fixing $C$ if we pay the images of the old payments. In the image graph every remaining free red inherits an anchor walk and hence an anchor path. Also, adding back all ambient edges and vertices with the same payments only merges classes and adds incidences. Thus any witness reached from the retained graph by such a map gives a successful solution by \cref{lem:pull,lem:matrix}, since nonplanarity at the end would imply nonplanarity at the start.

Among reachable witnesses minimize the following triple in lexicographic order
\begin{equation}\label{eq:min}
 \bigl(|D|,\ \text{number of red vertices of }K,\ |E(K)|\bigr).
\end{equation}
Only the existence of this minimum is used. In particular $|D|\le p/2$. Each vertex of $K$ is within three steps in $K$ of the set $T=V(C)\cup D$. A free red reaches a paid red or the rim within two steps of its anchor path, and each blue has a red neighbor.

\subsection{A search for short cycles}\label{sec:short}

A family of simple cycles whose edge sets sum to $C$ over $\F$ covers the disk by its closed interiors. Indeed, a transverse path from any open face to the outside has odd total crossing parity, and taking closures gives coverage on edges and vertices. We allow overlaps. Our goal is to find such cycles with lengths at most $\theta p$ and total length $O(p)$, or to handle separately a central region.

Fix a shortest path in $\Gamma$ for every unordered pair of vertices, with the empty path allowed. Guess at most $\lceil 10000/\delta\rceil$ vertices by enumeration. Form all closed walks of length at most $\theta p$ made of at most three pieces between guessed vertices, each piece a fixed shortest path or an arc of $C$. Test by linear elimination over $\F$ whether their edge vectors span $C$. If so, use the walks of a representation, splitting at repeated visits and discarding backtracks. This gives the desired cycles, since there are constantly many walks per guess. The search is polynomial. We derive two consequences of its failure, one for the unknown $K$, the other for $\Gamma$ alone.

For a plane graph with a simple outer boundary, let $c(X)$ denote the size of the dual cut of a set $X$ of bounded faces. Count parallel dual edges separately. Its primal boundary $\rim X$ is even by cyclic order and hence decomposes into simple cycles. The boundary map on face indicators is linear and injective by dual connectivity. A minimum cut separating a bounded face from the outside has a simple cycle as boundary. Both sides are connected, since moving a component away from its own side would otherwise decrease the cut. Hence the cut is inclusion-minimal, and any simple cycle in its boundary already disconnects the dual. Its length is the shortest length of an enclosing cycle.

\begin{lemma}\label{lem:net}
If the search fails, some bounded face of $K$ is enclosed by no cycle of $K$ shorter than $(1-\delta)p$.
\end{lemma}
\begin{proof}
Suppose every bounded face has a cut of size below $t=(1-\delta)p$ separating it from the outside. The span of the indicators of bounded face sets of cut size below $t$ is closed under intersection. Indeed for two generators $X,Y$ we have
\[
 c(X\cap Y)+c(X\cup Y)\le c(X)+c(Y)<2t
\]
by counting dual edges. At least one set on the left is a generator, so the other belongs to the span by the indicator identity. Intersection is bilinear on indicators over $\F$, proving the assertion for the span. It is therefore closed under union too, so it contains the full set of bounded faces. Taking boundaries and decomposing them expresses $C$ as a sum of cycles of length below $t$.

Let $r=\lfloor\delta p/16\rfloor$. In $K$ take a maximal set of vertices mutually at distance greater than $r$. If it has at least two members, the disjoint balls of radius $\lfloor r/2\rfloor$ around them each contain at least $r/20$ members of $T$. Follow a shortest path toward another member for $\lfloor r/2\rfloor-3$ steps. Every visited vertex is within three steps of a landmark in $T$ in the ball, and a landmark accounts for at most seven vertices of a shortest path. Add samples around $C$ with successive arc lengths at most $r$, using $\lceil p/r\rceil$ samples. Since $|T|\le 3p/2$, the total number of sites is at most $30p/r+\lceil p/r\rceil<10000/\delta$.

Send every rim vertex to its preceding sample, fixing the samples. Send every other vertex to a site within $r$ steps. Replace edges linearly over $\F$ by the fixed shortest paths in $\Gamma$ between the sites of their ends. Call this map $F$. For a cycle in the sum, split its traversal into at most three segments of length at most $\lceil p/3\rceil$. Replace each segment by the direct path between the sites of its ends. The difference from its $F$-image is a sum of triangles of fixed paths, using the first site and each successive pair of sites along the segment. Such a triangle has length at most $2\lceil p/3\rceil+1+6r$. The direct paths together have length below $(1-\delta)p+6r$. Both bounds are at most $\theta p$. Thus $F(C)$ lies in the searched span. Finally $C+F(C)$ is a sum over consecutive samples of the rim arc and the fixed path, of total length at most $2r$ per pair. This contradicts failure of the search.
\end{proof}

\begin{lemma}\label{lem:center}
If the search fails we can find a point $f_*$ in a bounded open face of $\Gamma$ with the following property. Every walk of length at most $h=0.499p$ between rim vertices, closed by a shorter rim arc, surrounds $f_*$ evenly.
\end{lemma}
\begin{proof}
Use the rim as a circle of circumference $p$ with its arc metric. Two antipodal vertices at graph distance at most $h$ would give a successful guess. Close the fixed shortest path by each half of the rim. More generally, suppose three rim vertices have successive cyclic gaps at most $p/2$ and have a common center in $\Gamma$ such that the sum of any two distances to the center is at most $h$. Use fixed shortest paths to the center and close consecutive pairs by the corresponding arcs. The three walks sum to $C$ and each has length at most $0.999p$. Thus neither configuration exists.

Write $d(v)=\dist_\Gamma(v,C)$. Use the subgraph consisting of edges $uv$ with $d(u)+1+d(v)\le h$ and their ends. It contains $C$ and every walk under consideration. Label its vertices by nearest rim vertices using a shortest-path forest rooted at $C$. The forest paths from these vertices stay in the subgraph, since every included vertex has $2d(v)\le h$. Labels on adjacent vertices cannot be antipodal. Give each oriented edge the signed shorter displacement between its labels. The sum around the rim is $p$ in a suitable orientation, so some bounded face has nonzero sum around its boundary. Choose $f_*$ in that face away from the rest of $\Gamma$.

The labels on any rim-to-rim walk $P$ of length $l\le h$ lie on an open semicircle. Otherwise they contain an antipodal pair or a triple as above. Indeed, if the labels do not fit in an open semicircle their convex hull contains the center of the circle, and a triangle or segment of labels contains it by triangulating the hull. For occurrences at times $s\le t$ the label distance through the forest and the subwalk is at most $s+(t-s)+(l-t)=l$. For three occurrences use the middle one as center. For the two extreme labels use the preceding calculation through that center, and for pairs with the middle label use its forest distance bounded by either the elapsed or the remaining length. This gives a forbidden configuration.

The shorter closing arc also lies in that semicircle. If the closed walk surrounds $f_*$ oddly, the selected face lies in the odd region. Each of its boundary vertices either lies on the walk or reaches it along its forest path, since the latter ends at the rim. Labels are constant along a forest path, so every label on the face boundary lies in the same open semicircle. The signed displacements there telescope in a linear coordinate, contradicting the choice of face. Everything used to choose the point is computable from the embedding and distances.
\end{proof}

\subsection{Projecting a witness onto a cycle}\label{sec:flow}

We record a consequence of dual flow. Let a connected bipartite plane graph have outer boundary $C$ of length $p$ and a bounded face $f$. Let $q\ge4$ be the shortest length of a cycle enclosing $f$. Send $q$ edge-disjoint dual paths from the outside to $f$, using the minimum cut characterization above. Orient them toward $f$. The remaining dual multigraph has even degrees since facial walks and $q$ are even. Orient it along closed trails. The only nonzero divergences are $q$ and $-q$ at the two terminals.

Assign to each primal traversal increment $+1$ or $-1$ according to the crossing direction of its dual edge, so the sum around $C$ is $q$. The signed sum around any simple cycle is the sum of the divergences inside up to sign, hence divisible by $q$. Splitting closed walks shows that integration from a base vertex modulo $q$ defines a bipartition-preserving homomorphism $\phi$ to an abstract $q$-cycle. The rim maps to a walk of winding one. In particular if $q=p$, the map is a \emph{retraction} to the rim, fixing every rim vertex after aligning the cycles.

Assume the short-cycle search failed and use the face of \cref{lem:net} for $K$. Thus $p\ge q\ge (1-\delta)p$. In particular for $u,v\in C$,
\begin{equation}\label{eq:rimdist}
  \dist_C(u,v)\le \dist_K(u,v)+p-q .
\end{equation}
Indeed, on the shorter arc of length $l$ the signed sum lies between $l-(p-q)$ and $l$ since there are only $(p-q)/2$ backward steps. Both ways around the image cycle give distance at least $l-(p-q)$, using $l\le p/2$.

\begin{lemma}\label{lem:fold}
If $K\ne C$, then $\mu=|D|-|\phi(D)|<p-q$.
\end{lemma}
\begin{proof}
On $C$ pay every red whose image is in $\phi(D)$ or has more than one preimage on the rim. There are $(p-q)/2$ excess red occurrences in the rim walk, hence the cost is at most $|\phi(D)|+p-q$. For a repeated coordinate split the walk at its cyclically consecutive occurrences. The windings sum to one and $p<2q$, so one interval winds once and the others have winding zero. The first visits every coordinate. Thus in each zero-winding interval every red occurrence is paid, including red endpoints. All preimages on the rim of the repeated coordinate therefore coincide after contraction.

Map each vertex to any rim occurrence of its coordinate, interpreted after these payments. Each edge of the image cycle is traversed by the rim walk, so incidences are respected and paid classes map to classes. This gives an allowed map fixing the rim after contraction. If $\mu\ge p-q$ this would use no more payments and strictly fewer edges, contradicting \eqref{eq:min}.
\end{proof}

\subsection{All branches are near the rim}\label{sec:branch}

A vertex of degree at least three in $K$ is a \emph{branch}. Distances in this subsection are in $K$. We first record consequences of minimality.

The graph $K$ has no cut vertex. A component separated from the rim by one vertex could be mapped by bipartition to an edge on the retained side at that vertex. This fixes the rim and cannot increase cost. It removes edges, contradicting \eqref{eq:min}. The same argument rules out an off-rim leaf. Hence face boundaries are simple cycles, since a repeated facial vertex would give a separating curve through two corners at that vertex.

Every branch $z$ off $C$ has three paths to distinct rim vertices disjoint except at $z$. Otherwise unit vertex capacities, with unlimited capacity at $z$, give a cut of at most two vertices separating $z$ from the rim, possibly cutting rim vertices. Take the component of $z$ after this cut and its actual neighbors in the cut. There must be two neighbors $s,t$. Retract this subgraph onto a shortest $s$--$t$ path of length $l$. Map a vertex to its distance from $s$ along the path, alternating between positions $l-1,l$ according to parity for distances beyond $l$. Adjacent distances differ by exactly one by bipartiteness. Glue this map to the identity. It removes an edge at $z$, a contradiction.

A free red off $C$ cannot be incident with just one class. Remove it, mapping it to that class. No other anchor path needs it internally. Also, a singleton blue off the rim with no rim neighbor cannot have all its neighbors incident with one other class. It could be removed and mapped to that class. Its neighbors are free, so it cannot be needed in an anchor path to the rim. In both cases connectivity is preserved.

\begin{lemma}\label{lem:branch}
If the search fails, every branch is at distance at most $\eta p$ from the rim in $K$.
\end{lemma}
\begin{proof}
Assume $K\ne C$, and let $L=\lfloor\eta p/2\rfloor$. Call a class large if it contains at least $(L-3)/2$ paid reds. There are at most $s=p/(L-3)$ such classes. For each large class $A$, the coordinates $\phi(D\cap A)$ form an interval of red positions in the $q$-cycle, possibly all of them. A path in the class takes steps of zero or two between successive red coordinates. Mark both ends of every proper such interval, and every coordinate with two or more paid preimages. This marks at most $2s+\mu$ coordinates.

Let $y$ be a free red at distance at least $L$ from the rim. Its anchor path uses a large class $A$ and gives a paid red $d\in A$ within two steps. It also touches a different class. If that class has a paid red, one such $d'$ is within two steps of $y$. Otherwise it is a singleton blue with no rim neighbor. By the preceding simplification it has a neighbor $y'$ not incident to $A$. This free red is at distance at least $L-2$ from the rim, so its anchor path gives $d'\notin A$ paid within four steps of $y$. In either case, if $\phi(d')\in\phi(D\cap A)$, this coordinate was marked. Otherwise the walk of red coordinates from $\phi(d)$ through $\phi(y)$ to $\phi(d')$ exits the interval through a marked endpoint. Thus $\phi(y)$ is within four cycle edges of a mark.

Consequently every such $y$ is within two steps of the set $X$ of payments whose coordinates lie within six edges of a mark. At most seven red coordinates are within six edges of any red position, so
$|X|\le7(2s+\mu)+\mu=14s+8\mu$.
If a branch $z$ is at distance at least $2L$ from $C$, the free reds in its radius-$L$ ball occupy at most $5|X|$ distance levels from $z$. Each of its three disjoint paths to the rim visits every level from 1 to $L$, including at least $\lfloor L/2\rfloor$ red levels by bipartiteness. The whole ball maps to at most $L+1$ red coordinates. Counting payments gives
\[
 3(\lfloor L/2\rfloor-5|X|)\le L+1+\mu,
 \qquad L/2\le 210s+121\mu+4.
\]
But $s\le 3/\eta$, $\mu<\delta p$ by \cref{lem:fold}, and $L/2\ge\eta p/4-1/2$. This contradicts \eqref{eq:constants} for $p\ge p_0$.
\end{proof}

A \emph{strand} is a maximal path of nonrim edges with internal vertices off the rim of degree two in $K$. Its distinct ends are branches or rim vertices, by the absence of cut vertices. Each strand is shortest in $K$. If there were a shorter path between its ends, it would avoid the strand interior. Map the strand to that path with backtracking to make up the even length difference. This removes edges at no extra cost. A strand has at most two internal free reds, since an anchor path from a third one between the others would have to cross one of them. Thus a strand of length $l$ has at least $l/2-3$ internal payments and $l\le p+6$.

\section{Short approaches to a long strand}\label{sec:arms}

Call a vertex \emph{far} if its distance from $C$ in $\Gamma$ exceeds $\rho p$. By \cref{lem:branch} every far vertex of $K$ lies inside a strand $P$ whose ends have distance at most $\eta p$ from $C$ in $K$. Its length $l$ satisfies
\begin{equation}\label{eq:long}
 l>2(\rho-\eta)p>0.4979p .
\end{equation}
We will enclose both ends of every such strand in regions reached by short paths from the rim. We first explain the local shortening operation. Its cost must take into account free reds on the paths.

\subsection{Replacing an exposed boundary path}

Consider a closed disk in the drawing with boundary in $\Gamma$ and a simple path $A$ of $K$ on its boundary. Assume no rim vertex lies in the open disk or internally on $A$, and all $K$-edges at internal vertices of $A$ other than the path edges lie in the closed disk. Call $A$ \emph{exposed} in the disk. We may work either in $\Gamma$ restricted to this disk or just in the restriction of $K$.

\begin{lemma}\label{lem:sweep}
Let $Z_0$ be any set of paid reds off $A$ in the disk. Give length zero to edges incident with $Z_0$ and one to other edges. The distance between the ends of $A$ in this metric is at least $|A|$.
\end{lemma}
\begin{proof}
Take a simple shortest path $Q$ in the chosen graph. Its visits to $A$ are in order, since otherwise a prefix and a suffix of $Q$ have alternating endpoints in the disk. Replace the portion of $K$ swept between $A$ and $Q$ by $Q$. More precisely, for each excursion of $Q$ off $A$, remove the old open subarc of $A$ and the material strictly between that subarc and the excursion. Keep the excursion and its ends. Exposure means there is no other contact to preserve, even when $Q$ touches other parts of the disk boundary.

Contract the zero steps of $Q$ temporarily. Its positions now alternate between blue and ordinary red, since a discounted internal red merges the two blues next to it. Map the swept material to these positions by weighted distance from the initial endpoint in the disk. For distances beyond the final position alternate between the last two positions by parity. If there is only one position use it throughout. Along $Q$ these distances are prefix lengths. After treating every discounted red as blue, a unit edge changes color and a zero edge preserves it. Hence a unit edge maps to consecutive positions and a zero edge to a single blue position, with everything contracted in the one-position case.

Retain old payments outside the removed material, including on $Q$, and pay each ordinary red position receiving a removed payment. All discounted reds on $Q$ were already paid, and no removed payment is charged twice. This gives an allowed map on classes and free reds, consistent with the unchanged graph on $Q$. Every new free red on $Q$ has a preimage on $A$, since the distances along $A$ attain every integer up to the length of the contracted path. This preimage is free, and its anchoring walk transfers. Connectivity follows as well.

If the weighted length were smaller than $|A|$, then $Q$ would have fewer ordinary internal reds than $A$ has internal reds, by alternation and the fixed endpoint colors. Every discounted red on $Q$ was already present off $A$. Even retaining all other old reds off $A$ would give strictly fewer reds, contrary to \eqref{eq:min}.
\end{proof}

We will also use a direct contraction. If a simple cycle of $K$ cuts off a disk, we can pay all its reds and remove all material strictly inside, mapping it to the resulting single class. No rim vertex is lost. Any outside anchor walk using the removed part can follow the paid boundary instead. In particular a cycle of length below $0.2p$ cannot enclose the interior of a strand satisfying \eqref{eq:long} disjoint from the cycle except possibly at its ends. We would save at least $l/2-3$ payments for a cost of less than $0.1p$.

\subsection{Two exposed arms}

\begin{lemma}\label{lem:pocket}
Suppose two paths $A=w\ldots a$ and $B=w\ldots b$ of $K$ meet only at $w\notin C$, and a path $U$ of $\Gamma$ joins $a,b$ with no other point on either arm. If both arms are exposed in the disk bounded by $A,B,U$, then
\[
 |U|\ge\max\{|A|,|B|\}-20.
\]
\end{lemma}
\begin{proof}
We prove the bound for $A$. We first find a path of $K$ in this disk from $w$ to $U$, avoiding $A-\{w\}$ until its last point, with at most six free internal reds.

For a free red internal to $B$, follow an anchor path up to its first visit to $w$ or $U$. It stays in the disk by exposure, and every rim point of the disk lies on $U$. Call the red left-accessible if it can reach $w$ with paid internal reds avoiding $U$ and the rest of $A$. Call it right-accessible if it can reach $U$ with paid internal reds avoiding $A$ until its last point. These paths must stay in the disk. For a red of neither kind, called obstructed, the stopped path must meet $A$ internally before reaching $w$ or $U$.

Two free reds of the open arm $B$ with a free red $y$ between them cannot be joined within the disk avoiding $w,U$ with all internal reds paid. Otherwise such a path avoids $y$ and has an excursion $J$ off $B$ with ends straddling $y$. This follows by taking successive visits on opposite sides of $y$. The excursion and the intervening subarc bound a smaller disk away from $w,U$, with no material attached on the other side of the open subarc. All of $J$ except possibly its free endpoints belongs to one class. Remove the smaller disk's contents and the open subarc, keeping $J$. Map all removed material to that class. Any paid connection to retained material through $J$ already meets this class, and free endpoints remain incident with it. An anchor path entering the removed part can be rerouted on $J$ since it cannot pass internally through a free endpoint. This preserves connectivity and all necessary incidences and removes at least the red $y$, contradicting \eqref{eq:min}.

There are at most four obstructed reds. Otherwise take the first, third and fifth, in order from $w$, and truncate the stopped paths from the first and fifth at their first internal visit to $A$. If the third stopped path reaches $w$, it meets the first truncated path by alternation of endpoints on the disk boundary. If it reaches $U$, it meets the fifth. The intersection is away from $w,U$ and cannot be at either free starting red. This gives a forbidden connection from the preceding paragraph.

Take the last left-accessible red and the first right-accessible red, using $w$ and $b$ respectively if needed. If they occur in this order, join their access paths along $B$. Only these two vertices and at most four obstructed reds on that segment can be free. In the reverse order their access paths meet by alternation and can be spliced. Coincident starts work as well. Remove loops and stop on reaching $U$, obtaining the asserted path $T'$.

Discount the paid internal reds of $T'$ in \cref{lem:sweep}. They lie off $A$. Going from $a$ along $U$ to $T'$ and then to $w$ costs at most $|U|+14$, counting two edges per free internal red and at most two end edges. This proves the bound for $A$, and interchanging the arms gives the other bound.
\end{proof}

\subsection{Finding the approaches in the witness}

\begin{lemma}\label{lem:approach}
Let $P$ be a strand containing a far vertex. At each end $w$ off the rim there are two paths in $K$ from $w$ to distinct rim vertices, disjoint except at $w$ and meeting the rim only at their ends. Their total length is below $0.081p$, and the shorter rim arc between their feet has length below $0.082p$. Together they cut off a disk missing the open strand. Each path consists of an exposed prefix on a face incident with $P$ followed by a tail of length at most $M=1000$.
\end{lemma}
\begin{proof}
Let $b'$ be the other end of $P$. Every $w$--$b'$ path in $K$ avoiding the interior of $P$ contains at least $l/2-3$ free reds, counting its ends. Otherwise pay its free reds and map the open strand into the resulting single class. The removed strand saves at least $l/2-3$ payments, with all incidences at its ends preserved. Anchor paths through it can use the paid replacement. This contradicts minimality.

Let $R_1,R_2$ be the complementary $w$--$b'$ paths on the two faces incident with $P$. They are internally disjoint. If they had a common internal vertex $v$, join it to an internal vertex $z$ of $P$ by arcs in the two open faces. The resulting Jordan curve meets $K$ only at $v,z$ and separates $w,b'$, since it passes through opposite sectors at $z$. The rim minus $v$ is connected and avoids $z$. Thus one of the ends is an off-rim branch separated from the rim by two vertices, impossible by the three disjoint paths proved in \cref{sec:branch}.

Both $R_i$ are long enough to take a prefix of length $\lfloor0.04p\rfloor$, by the free-red bound. Stop earlier at the first rim visit. Each such prefix is shortest in $K$. Indeed, take a shorter path and an excursion of it between prefix vertices shorter than the intervening segment. Such an excursion exists by summing the lengths between successive visits. The shortcut cannot enter the strand interior since a simple path doing so would traverse all of $P$. The small cycle obtained has length below $0.081p$, so it cannot enclose the open strand by the contraction following \cref{lem:sweep}. The incident face along the prefix is therefore outside this cycle, making the replaced segment exposed inside it. Apply \cref{lem:sweep} without discounts in $K$ to contradict the shortcut.

We claim that on a prefix not reaching the rim there is a vertex between positions $\lceil0.001p\rceil$ and $\lfloor0.04p\rfloor$ at distance at most $M$ from the rim in $K$. Suppose otherwise, and call this block of positions the interval. Every free red there is incident by its anchor path with a class containing at least 499 payments. There are at most $p/998$ such classes. Removing the interior of $P$ splits these classes into at most $p/998+2$ components in total, since only the two strand ends can attach a remaining part to the removed strand. No incidence witnessing the assignment of an interval vertex is removed, since internal vertices of $P$ have degree two.

Assign each free red in the interval one such remaining component. Traverse the interval, jumping at each free red through its assigned component to its last occurrence in the interval and then resuming after it. Only the two ends of a jump can be free reds and each component is used at most once. Thus the last vertex $t$ of the prefix can be reached from $w$ avoiding the strand interior with at most
\[
 0.0005p+2(p/998+2)+3
\]
free reds, counting the initial portion before the interval.

If $t$ is a branch take $v=t$. Otherwise take in turn either endpoint $v$ of its own strand, reachable with at most three additional free reds. Each $v$ has a rim contact within $\eta p$ steps, as do $w$ and $b'$, by \cref{lem:branch}. Fix one such contact for each. These short paths avoid the interior of $P$, since they cannot traverse $P$ and have no endpoint internal to it. Following the route to $v$, the paths to the rim, and the shorter rim arc to the contact of $b'$ gives a $w$--$b'$ walk avoiding the open strand. If the arc has length $a$, this walk uses fewer than $0.0027p+a/2$ free reds by the preceding count and \eqref{eq:constants}. The same bound holds using $w$ itself in place of $v$. Removing loops and using \eqref{eq:long} gives $a>0.491p$ in each case. Thus all these contacts lie in an interval of length $0.018p$ around the antipode of the contact of $b'$. Connecting through those contacts gives $\dist_K(w,v)\le (0.018+2\eta)p<0.0181p$ for each $v$. If $t$ is internal to a strand, that strand is shortest, so its length is at most $2\cdot0.0181p$ by going via $w$. Using the nearer end gives $\dist_K(w,t)\le0.0362p$ in all cases, contradicting the prefix distance $\lfloor0.04p\rfloor$.

On each side use the prefix up to the rim if reached. Otherwise go to the guaranteed position and append a path of length at most $M$ to the rim. Stop at the first rim point and trim loops. By prefix geodesicity a nonempty tail departs at distance at least $0.001p-M$ from $w$. The tails cannot enter the open strand since their only possible entrances are the ends, both too far away.

If the arms meet away from $w$, at least one tail is used. There is then a connector between the two prefixes, of length at most $2M$, internally disjoint from both, with at least one attachment at distance at least $0.001p-M$ from $w$. Indeed take a tail up to its first visit to the other prefix or splice the two tails at a meeting, trimming at the prefixes. No tail can return to $w$. The connector and the subprefixes bound a cycle shorter than $0.081p$ missing the open strand, which therefore lies outside by the same contraction argument. Both incident faces are outside, so \cref{lem:pocket} contradicts the short connector. The arms are disjoint as claimed.

Their combined length is below $0.081p$. By \eqref{eq:rimdist} the shorter arc has length below $0.082p$. The resulting cycle has length below $0.2p$, hence again leaves the open strand outside. Its two facial prefixes are exposed since their respective faces are outside.
\end{proof}

\section{Enclosing the approaches}\label{sec:enclose}

The preceding paths depend on $K$. \Cref{fig:crest} shows how we extend the two approaches to a path between fixed rim vertices. We need a short boundary enclosing all their possible endpoints, computable in $\Gamma$ alone. We give the geometric argument for an arbitrary connected plane graph $G$ with a simple outer cycle. It allows a constant number of exceptional edges anywhere along the paths.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=.94,line cap=round,line join=round,every node/.style={font=\small}]
\begin{scope}
\coordinate (w) at (0,2.45);
\coordinate (a) at (-1.45,.48);
\coordinate (b) at (1.58,.64);
\coordinate (l) at (-2,0);
\coordinate (r) at (2,0);
\fill[ink!9] (l)--(a)--(-1.1,1.54)--(w)--(.92,1.75)--(b)--(r)--cycle;
\draw[gray] (-3.1,0)--(3.1,0) node[right,text=black] {$C$};
\draw[thick] (w)--(-1.1,1.54)--(a)--(-2.45,.43);
\draw[thick] (w)--(.92,1.75)--(b)--(2.55,.68);
\draw[ink,very thick,dashed] (l)--(a) (r)--(b);
\draw[thick] (w)--(-.13,3.27)--(.15,3.94) node[right] {$P$};
\draw[ink,very thick] (-2.75,0)--(l) (r)--(2.75,0);
\foreach \z in {w,a,b,l,r}{\fill (\z) circle (1.65pt);}
\foreach \x in {-2.75,2.75}{\fill[ink] (\x,0) circle (2pt);}
\node[above right] at (w) {$w$};
\node at (-1.24,2.5) {$F_1$}; \node at (1.37,2.6) {$F_2$};
\node[below] at (l) {$l_0$}; \node[below] at (r) {$r_0$};
\node[below] at (-2.75,0) {$l$}; \node[below] at (2.75,0) {$r$};
\node at (0,.68) {base side};
\end{scope}
\begin{scope}[xshift=7.8cm]
\coordinate (l) at (-2.85,0); \coordinate (r) at (2.85,0);
\coordinate (x) at (-1.75,1.47); \coordinate (y) at (1.54,1.67);
\fill[ink!9] (l)--(x)--(-.5,1.85)--(.6,1.33)--(y)--(r)
 .. controls (1.55,-.68) and (-1.55,-.68) .. cycle;
\fill[ink!22] (x)--(-1.13,2.85)--(.33,3.32)--(1.25,2.88)--(y)--(.6,1.33)--(-.5,1.85)--cycle;
\draw[thick] (l)--(x)--(-.5,1.85)--(.6,1.33)--(y)--(r);
\draw[ink,very thick] (x)--(-1.13,2.85)--(.33,3.32)--(1.25,2.88)--(y);
\draw (l)--(r);
\draw[gray,dashed] (l) .. controls (-1.55,-.68) and (1.55,-.68) .. (r);
\foreach \z in {l,x,y,r}{\fill (\z) circle (1.65pt);}
\node[below left] at (l) {$l$}; \node[below right] at (r) {$r$};
\node[left] at (x) {$x$}; \node[right] at (y) {$y$};
\node at (0,.63) {$D(P)$}; \node at (-.57,1.53) {$P$};
\node[above] at (.33,3.32) {$Q$};
\node at (-.1,2.32) {lens}; \node[below] at (0,-.5) {$I^+$};
\end{scope}
\end{tikzpicture}
\caption{Left, the two faces $F_1,F_2$ along the strand $P$ expose the approaches to $w$. Dashed tails reach the rim, where padding extends the path to pegs $l,r$. Right, in the notation of \cref{lem:outer}, replacing the $x$--$y$ segment of a crest $P$ by $Q$ adds the darker region to its base side.}\label{fig:crest}
\end{figure}

\subsection{Paths with two distance labels}

Fix a rim interval $I$ from $l$ to $r$ of length $m>0$, with distinct ends. Draw a copy $I^+$ of equal length just outside it and a complementary arc $J^+$ outside the rest of the rim, meeting the old graph only at $l,r$. They form the boundary of a larger disk. For a simple $l$--$r$ path $P$ in $G$ call the closed disk bounded by $I^+$ and $P$ its \emph{base side} $D(P)$. This includes $I$, so the artificial copy never shortens a path between old vertices. The other closed side, bounded by $J^+$ and $P$, is the outer side. We only use old edges on this latter side.

Fix a length cap $q_0$ and a constant integer $H\ge0$. A \emph{crest} is such a path $P$ of length $n\le q_0$ with the following certificate. Designate its edges left, right or exceptional, with at most $H$ exceptions and all left edges preceding all right edges. At position $i$, numbered from 0 to $n$, let $f_L(i)$ count the left edges already traversed and $f_R(i)$ the right edges still to come. Require
\begin{equation}\label{eq:labels}
 |f_L(i)-f_L(j)|,\ |f_R(i)-f_R(j)| \le d_{D(P)}(i,j)
\end{equation}
for every pair of positions, using all paths in the base side. In particular the two counts $L,R$ of designated edges are at most $m$. A crest is maximal if its base side is inclusion-maximal among base sides of crests. We identify these disks with their sets of open faces in the enlarged drawing, taking closures for their boundaries.

\begin{lemma}\label{lem:enclosure}
For fixed $H$ the union $Y$ of all base sides can be found in deterministic polynomial time. It has $O_H(m)$ separating old edges, each on a crest. If nonempty it is connected by face adjacency, contains the face at $I^+$ and avoids the face at $J^+$.
\end{lemma}

We first prove the labeling and enumeration facts, then bound the cut.

\begin{lemma}\label{lem:suffix}
Let $0,\ldots,n$ be successive vertices of a boundary arc in a disk, and let $d$ be distance in its drawn graph including the boundary arc. For $0\le a\le n$ the labels
\[
 g(i)=\min_{z\ge\min(i,a)}d(0,z)
\]
are nondecreasing and satisfy $|g(i)-g(j)|\le d(i,j)$.
\end{lemma}
\begin{proof}
Take $i<j$ with $i<a$, and a minimizer $z$ for $i$. If $z\ge j$ the labels agree. Otherwise $i\le z<j$, and a shortest path from 0 to $z$ meets one from $i$ to $j$ by alternation or a common endpoint. Therefore $g(j)\le d(0,j)\le g(i)+d(i,j)$. The other cases follow from monotonicity and constancy past $a$.
\end{proof}

In particular split a path at position $a$ into arms of lengths $a,n-a$. Suppose the inside distance from $l$ to the opposite arm, including the split vertex, is at least $a-d_l$, and symmetrically from $r$ at least $n-a-d_r$. Mark the unit increments of $g$ left, and use the reversed construction for right edges. This gives \eqref{eq:labels} with at most $d_l+d_r$ exceptions.

\begin{lemma}\label{lem:outer}
On the outer side of a maximal crest, every excursion with endpoints on the crest and otherwise disjoint from it, using no crest edge, is strictly longer than the segment it bypasses.
\end{lemma}
\begin{proof}
If the claim fails, there is a shortest $l$--$r$ path on the outer side different from $P$. Indeed one can replace the bypassed segment at no extra length. The new shortest path visits $P$ in order by alternation. Take one of its proper excursions $Q$ from $x$ to $y$. Write $m'$ for the old segment length and $d\le m'$ for the length of $Q$. In the closed lens bounded by the two segments, $Q$ is shortest.

Apply \cref{lem:suffix} to the old segment in the lens, numbered from $x$ to $y$, with $a=m'$. Its label $g$ runs from $0$ to $d$ by zero or unit increments. Extend it to $Q$ by the position $j$ from $x$. It remains nonexpanding on the whole boundary of the lens. Indeed for an old position $i$ and a vertex $Q_j$,
\[
 g(i)\le d_{\rm lens}(x,i)\le j+d_{\rm lens}(i,Q_j).
\]
Conversely a shortest path from $x$ to a minimizer $z\ge i$ for $g(i)$ meets one from $i$ to $Q_j$ by alternation or a common end. Hence $j\le g(i)+d_{\rm lens}(i,Q_j)$.

Keep only the old edge designations at the unit increases of $g$, transferring them in order to $Q$. The resulting path is simple, no longer, and has no more exceptions. On the old base side, recompute the labels on the entire old crest counting only the retained designations and the unchanged edges. Differences can only decrease. On the lens boundary these labels are functions of $g$ changing by at most one per step, so the lens inequalities hold too. They agree on the old segment. Splitting a path at passages between the two regions gives \eqref{eq:labels} in the enlarged base side. This strictly enlarges the disk, a contradiction.
\end{proof}

Consequently every global shortest path between two vertices of a maximal crest stays in its base side. An outer excursion would be at most as long as the old segment. In particular \eqref{eq:labels} now holds for global distances.

Enumerate ordered lists of at most $H$ directed exceptional edges, a split vertex between the two kinds of counted edges and the division of the list at this vertex. The remaining runs on either side must be globally shortest between their prescribed endpoints, by \eqref{eq:labels}. Recover the left runs successively from $l$ toward the split. At $l$ sweep in rotation from $J^+$ toward $I^+$. Use the first edge decreasing the distance to the current run endpoint by one. At subsequent vertices sweep in the same sense, starting just after the reverse incoming edge, using the preceding exceptional edge at a run start. This scans the outer side first. For a maximal crest a strictly earlier eligible edge would begin an outer departure extendible to a shortest path between the run endpoints, which we just excluded. Recover the right runs from $r$ in reverse fashion. Empty runs use no step. Check simplicity, lengths, designations and \eqref{eq:labels} on the concatenation, discarding invalid guesses. This polynomial enumeration lists all maximal crests and only certified paths. Thus it finds the union $Y$.

\subsection{Bounding the boundary of the union}

In the dual within the enlarged disk use only edges crossing old edges. Write $s,t$ for the faces at $I^+,J^+$ and $c$ for cut size in this dual. It is connected by transverse arcs. Each crest disk $A$ contains $s$, avoids $t$, is connected by face adjacency, and has cut size its crest length. Every set containing $s$ and avoiding $t$ has among its cut edges a primal $l$--$r$ path. Indeed, counting transitions around vertices gives even degree except at $l,r$, where the first and last face colors differ.

For a maximal crest disk $A$ and every superset $U$ avoiding $t$,
\begin{equation}\label{eq:outcut}
 c(U)\ge c(A).
\end{equation}
A transition path for $U$ cannot go strictly into $A$. Split it at visits to the crest of $A$. Each part is at least the absolute change in position on the crest by \cref{lem:outer}. These changes sum to at least the full length of the crest.

Let $A,B$ be maximal crest disks with chosen counts $L_A,R_A,L_B,R_B$. Then
\begin{equation}\label{eq:intersection}
 c(A\cap B)\ge L_*+R_*,
 \qquad L_*=\min(L_A,L_B),\quad R_*=\min(R_A,R_B).
\end{equation}
Every transition edge for the intersection lies on at least one of the two crests. Split that crest between the left and right edges. Before the split both ends of the edge have right label at least $R_*$, hence global distance at least $R_*$ from $r$. After the split both have distance at least $L_*$ from $l$. On a transition path from $l$ to $r$, a change between these conditions therefore gives a vertex satisfying both. For a zero threshold use the corresponding endpoint, applying the other label to the full crest. This proves \eqref{eq:intersection}.

If $R_B\le R_A$ and $U\supseteq A$ avoids $t$, submodularity first on $U,A\cup B$, using \eqref{eq:outcut} for their intersection, then on $A,B$, gives
\begin{align*}
 c(U\cup B)-c(U)&\le c(A\cup B)-c(A)\\
 &\le c(B)-c(A\cap B)\le \max(0,L_B-L_A)+H.
\end{align*}
Choose one maximal disk per coordinatewise maximal pair of counts. These at most $m+1$ pairs have strictly increasing left counts and strictly decreasing right counts when sorted. Adding in this order telescopes the left increments. For the union $U$ of these disks we get
\[
 c(U)\le 2m+(m+1)H,\qquad
 c(X\cup B)\le c(X)+H \quad(U\subseteq X\subseteq Y)
\]
for every maximal disk $B$, since one chosen pair dominates its counts.

\begin{proof}[Proof of \cref{lem:enclosure}]
It remains to handle a nonempty family with potentially many maximal disks for the same counts. Minimize $c(X)=d$ over $U\subseteq X\subseteq Y$. Then $X$ is connected, since $U$ is connected and removing any extra component would lower the cut. For $i=0,\ldots,H$ let $R_i$ be the union of all connected supersets of $X$ contained in $Y$ of cut size at most $d+i$. By submodularity and minimality, $c(R_0)=d$. Also $R_H=Y$, since $X$ together with any maximal disk is eligible.

For $i\ge1$, start with $R_{i-1}$ and add the eligible sets $Q$ for $R_i$ one at a time. For the current union $V$, submodularity bounds the increase by $c(Q)-c(Q\cap V)\le i$. When $Q$ leaves $R_{i-1}$, take the first edge leaving it along a path in $Q$ from $X$. If its far end already belongs to $V$, the component of $Q\cap V$ containing $X$ extends beyond $R_{i-1}$. Its cut has size at least $d+i$ by definition and integrality, and the other components only add cut edges. In this case there is no increase. Thus each edge leaving $R_{i-1}$ can account for a positive increase only once. It follows that
\[
 c(R_i)\le (1+i)c(R_{i-1}),\qquad
 c(Y)\le (H+1)!\bigl(2m+(m+1)H\bigr).
\]
Every edge leaving $Y$ leaves a constituent disk and lies on its crest. The other assertions follow from the enumeration and the common face $s$.
\end{proof}

\subsection{Applying the enclosure to the incidence graph}

Return to $\Gamma$ after failure of the short-cycle search. Select pegs around $C$ with successive spacings at most $\lfloor0.005p\rfloor$, using at most 202 pegs. For each oriented rim interval between distinct pegs with length at most $p/10$, apply \cref{lem:enclosure} with $q_0=\lfloor p/10\rfloor$ and $H=10000$. Mark the old bounded faces in the resulting unions.

\begin{lemma}\label{lem:approachcert}
Every nonrim endpoint of a strand of $K$ containing a far vertex lies on a crest for one of the selected intervals. No marked face contains $f_*$.
\end{lemma}
\begin{proof}
Take the two approaches of \cref{lem:approach}. In the disk cut off by them and the shorter rim interval, each facial prefix is shortest in $\Gamma$ restricted to the disk, by \cref{lem:sweep} without discounts. From the end of either prefix before its tail, the distance to the other prefix is at least the length of the first prefix minus 20. Indeed stop a path at its first visit to the other prefix. If this visit is the common apex use shortestness. Otherwise take the last point on the first prefix before that visit. The initial part costs at least the distance along the first prefix to this point. The rest and the two subprefixes toward the apex form a disk to which \cref{lem:pocket} applies. Its interior lies in the cut-off disk and the open subprefixes have the required exposure. Summing the bounds gives the assertion. This reasoning also covers a visit to the rim at an endpoint.

Let the two tail lengths be $s_1,s_2\le M$. A path from the left rim endpoint to the opposite full arm can be extended to one from the left prefix end to the opposite prefix by adding at most $s_1+s_2$ edges. Thus the defect relative to the full left arm is at most $20+2s_1+s_2$, and the analogous right defect is at most $20+2s_2+s_1$. By \cref{lem:suffix} we need at most $40+6M\le H$ exceptions.

Extend the rim interval outward to the two nearest flanking pegs and append these rim segments to the arms. Count the padding on its respective side. The path remains simple. Each padding segment has length at most $0.005p$, so both path and interval have lengths below $p/10$. In the base side the old graph along each added segment attaches to the central disk only at the old rim endpoint, since the newly enclosed strip is outside the old rim. Paths using the duplicate base can use the old rim interval at equal length. Splitting paths at the attachments therefore preserves \eqref{eq:labels}. This supplies the claimed crest. Its base side is included in the computed union even if the crest itself is contained in a larger disk and is never enumerated.

For any crest considered, slide its duplicate base back to the old rim interval. This preserves winding parity about $f_*$. The crest has length at most $p/10$ and is closed by its shorter rim arc, so \cref{lem:center} excludes $f_*$ from the base side.
\end{proof}

In the dual of $\Gamma$ take the union of the marked faces with the outside face. This set is connected. A path of adjacent faces to the artificial base face in a constituent disk leads to the outside when the artificial arcs are removed. Take the component of the complement containing $f_*$. Its own complement is connected, since every other component touches the marked union. The cut therefore gives a simple cycle $C_1$ enclosing $f_*$. Each edge of $C_1$ is on $C$ or a separating edge of one of the constantly many unions. Hence $|C_1|=O(p)$, and every vertex on it is within $p/20$ steps of $C$ in $\Gamma$, by following the shorter part of a crest to an endpoint. Every endpoint of a strand visiting a far vertex is on or outside $C_1$. For an endpoint off $C$ this follows from \cref{lem:approachcert}, since it is incident with a marked face on the base side.

\section{The central region and the recursion}\label{sec:recursion}

Let $A$ be the subgraph of $\Gamma$ induced by the vertices that are not far. Inside or on $C_1$ choose a shortest simple cycle $Z$ of $A$ enclosing $f_*$. Such a cycle exists since $C_1$ is eligible. Use a minimum dual cut in the restricted graph, with the face containing $f_*$ as terminal. The same cut argument works for disconnected graphs, or one can take the minimum over enclosing components.

Every vertex of $Z$ has a shortest path to $C$ with no edge strictly inside $Z$. Indeed any shortest path to $C$ stays in $A$. Among shortest paths minimize the number of edges strictly inside. An interior excursion between two vertices of $Z$ could be replaced by a no longer arc of $Z$ if one existed. Otherwise closing the excursion by the appropriate arc of $Z$ gives by parity a shorter cycle enclosing $f_*$ within $C_1$, a contradiction. This also gives a polynomial algorithm for the outward paths.

Mark the red vertices of $Z$ and, for each pair of distinct vertices of $Z$, those on one fixed shortest path between them in $\Gamma$ if its length is at most $p+6$. These are $O(p^3)$ marks. We next show that these marks suffice strictly inside $Z$ and that the outside can be covered by smaller disks.

\paragraph{Inside.}
Temporarily set aside the excursions strictly inside $Z$ of the strands visiting far vertices. Their ends are distinct vertices on $Z$, since the strand ends are on or outside $C_1$. A single edge can be such an excursion. Their internal vertices have no other incident edges of $K$. Every remaining interior part of $K$ reaches $Z$ within the remaining closed part. Follow a path to $C$ until it first reaches $Z$. It cannot enter the interior of a set-aside excursion before that visit. All remaining vertices there are in $A$.

In the component containing $Z$ of $A$ on and inside $Z$, no shorter cycle encloses $f_*$. Apply the dual projection of \cref{sec:flow} with rim $Z$ and the face containing $f_*$. This retracts the remaining interior parts to $Z$. Map each set-aside excursion instead onto the fixed shortest path for its ends, with backtracking for the even length difference. Its length is at most $p+6$ by the strand bound. The maps agree with the identity at $Z$, and together with the identity outside form a bipartition-preserving map fixing $C$. Overlaps in the image do not matter. Paying the images of the payments gives a successful solution of no greater cost by \cref{sec:witness}. Every payment strictly inside $Z$ is now marked.

\paragraph{Outside.}
Divide $Z$ into arcs of length at most $\lfloor p/2000\rfloor$, using constantly many arcs. At each division point fix an outward shortest path as above. Join each arc to its two paths. The resulting rim-to-rim walk has length at most $(2\rho+1/2000)p=0.4985p$. Close it by a shorter rim arc. The resulting walk has length at most $0.9985p$ and surrounds $f_*$ evenly by \cref{lem:center}. Summing over all arcs cancels the outward paths. The sum is $Z$ plus an even subgraph of $C$, which must be all of $C$ because $Z$ alone surrounds $f_*$ oddly. Split the walks into simple cycles and discard backtracks. These cycles have total length $O(p)$ and cover every open face outside $Z$ within $C$, by parity. They need not have disjoint interiors.

\begin{proof}[Proof of \cref{lem:move}]
Always mark the rim reds and use the constant case of \cref{sec:witness} when $p<p_0$. If the search in \cref{sec:short} succeeds, use its cycles as children. Otherwise use the central marks and the outside cycles just constructed. In either case include all child rim reds and recursively mark the disk inside each child, splitting into connected components with their inherited ports. Portless components need no marks, since they can be restored separately. The sum of component perimeters, measured as twice the number of ports, is the child perimeter.

For correctness start with the given deletions, applying the central motion first if needed. Process even overlapping children successively. At a child boundary a parent-private vertex is represented by its own name, and a parent port retains its name and individual erasure status. No parent port lies strictly inside. The currently remaining material outside the child is its exterior. A newly erased child boundary vertex loses its exterior incidences at that occurrence as well. This only takes a subgraph, and costs one for the vertex or parent port being erased. Other occurrences of that parent name may remain. Old erasures stay erased. The induction hypothesis therefore never increases cost or changes any exterior-private decision of the parent. A currently unmarked payment which still needs moving lies inside some child, by coverage of open faces and their closures and the marking of child rims. It disappears by the time that child is processed, and every new payment belongs to the union of the marks. This proves the required simultaneous conclusion.

All child perimeters are at most $\theta p$ and their sum is at most $A_0p$ for an absolute $A_0$. Choose an integer $d\ge3$ with $A_0\theta^{d-1}\le1/2$. The sum of their $d$th powers is at most $p^d/2$. This bounds the number of recursive calls and, with the $O(p^3)$ local marks and constant-size base cases, the total number of marks by $O(p^d)$. Each call uses a subgraph of the input drawing. All operations use rotations, facial walks, graph distances, cuts and enumerations with absolute constant exponents. They take deterministic polynomial time.
\end{proof}

\section{The kernel}\label{sec:kernel}

We give the reduction for general graphs. We first bound the number of vertices that have to be shared by the planar pieces and then the number of pieces. The global algorithm needs only \cref{lem:piece} from the disk argument.

\subsection{Finding the shared vertices}

Suppose a tree decomposition has bags of size at most $t$. We will apply the following rule several times, restricting all bags to the current graph when necessary. Consider connected vertex sets with a property monotone under connected enlargement and testable in polynomial time. Given a threshold $a$, we can either find $a$ disjoint such sets or mark fewer than $a$ bags meeting every such set.

Root the tree. Among nodes whose descendant subtree contains the entire traces of all vertices of some such set, choose a deepest one. To test a subtree, take all vertices whose traces are contained in it and test the connected components on them, using monotonicity. Record a successful component and mark the node. The union of the traces of a connected set is connected by edge coverage. Hence the recorded component uses the marked node by deepest choice, and no qualifying set avoiding this bag lies wholly below it. Remove its descendant subtree and repeat on the vertices whose traces remain entirely in the remaining tree. Every qualifying set avoiding the marked bags survives, since its trace union cannot straddle a removed node. The recorded sets are disjoint, proving the rule.

\begin{lemma}\label{lem:shared}
Given these bags and budget $k$, we can correctly reject or find disjoint sets $U,P$ of total size $(k+t+1)^{O(1)}$ with the following properties. The graph $G-U$ is planar. For every solution $S$ of size at most $k$,
\begin{enumerate}
\item for every connected vertex set $D$ off $U$ and every $A\subseteq U\setminus S$ of size at most two, $G[D\cup A]$ is planar, and
\item every component off $U\cup P$ has at most two neighbors in $U\setminus S$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use threshold $k+1$ for connected sets inducing a nonplanar graph. A packing rejects the instance. Otherwise the union $X$ of the marked bags has size at most $kt$ and $G-X$ is planar.

For each $x\in X$ use the rule off $X$ for sets inducing a nonplanar graph with $x$ restored. A packing forces $x$ into every solution, since otherwise some packed set would be untouched. In the other cases add the marked bags to $X$ after all these tests, obtaining $X_1$ of size at most $kt(1+kt)$. Any connected set off $X_1$ is planar together with any surviving $x\in X$.

For each pair of $X_1$ repeat off $X_1$ with the pair restored. A packing prevents both members from surviving. Add the marked bags in the other cases to $X_1$ to obtain $U$, of size at most $|X_1|+kt\binom{|X_1|}{2}$. For a pair within $X_1$ the required planarity follows from the test. For a pair avoiding $X$ it follows from planarity off $X$. For $x\in X$ and $w\in U\setminus X_1$, if $w$ touches $D$ use the singleton test for $x$ on $D\cup\{w\}$. Otherwise $w$ has degree at most one in the graph considered. Singletons and the empty set are covered as well.

Finally for each triple in $U$ use threshold $k+3$ off $U$ for connected sets touching all three vertices. A packing precludes survival of the triple, as three untouched sets would give a $K_{3,3}$ minor by contraction. In the other cases take the union $P$ of the marked bags, restricted to vertices off $U$. This costs at most $t(k+2)\binom{|U|}{3}$ vertices and gives the second property.
\end{proof}

\subsection{Keeping only polynomially many components}

Let $Z=U\cup P$, $z=|Z|$. For a component $D$ of $G-Z$ write $D[A]$ for $G[V(D)\cup A]$ with all edges within $A\subseteq Z$ removed. Keep $G[Z]$ and the union of the following selections of components. In each case take the entire class if it is smaller than the indicated number.
\begin{enumerate}
\item For each $x\in Z$, take $k+1$ with $D[\{x\}]$ nonplanar.
\item For each pair $x,y$ take $k+1$ touching both with $D[\{x,y\}]+xy$ nonplanar.
\item For each pair take $k+2z+2$ touching both.
\item For each triple take $k+3$ touching all three.
\end{enumerate}

\begin{lemma}\label{lem:thin}
Every solution of cost at most $k$ in the retained graph extends without further deletions to the whole graph.
\end{lemma}
\begin{proof}
Fix the planar residual and call a component untouched if no vertex in it was deleted. An omitted component cannot have three surviving neighbors in $Z$, by the triple selection and the $K_{3,3}$ minor. With no surviving neighbor it is a planar component. With one it can be attached at that vertex, since otherwise the singleton selection would have an untouched nonplanar witness.

Suppose its surviving neighbors are $x,y$. At least $2z+2$ retained components touching both are untouched. Each third surviving neighbor can occur in at most two of these, again by the $K_{3,3}$ minor. Thus at least two untouched components $D_1,D_2$ have precisely the surviving neighbors $x,y$. The omitted component has a planar closure with $xy$ added. Otherwise an untouched component of the second selection and an $x$--$y$ path through a distinct untouched component would contradict planarity by contracting that path to an edge. Also $D_1[\{x,y\}]+xy$ is planar by using a path through $D_2$.

Remove $D_1$ temporarily, leaving $xy$ by contraction. In a planar drawing insert the two planar closures along the edge in separate thin strips, using drawings with $xy$ on the outer face. Remove the temporary edge if necessary. This restores both components because $D_1$ had no other surviving neighbor. Repeat for each omission.
\end{proof}

\subsection{A single decision instance}

\mainresult*
\begin{proof}
Discard loops, multiple copies and isolated vertices, relabel consecutively and handle $k=0$ by planarity testing and $k\ge |V(G)|$ directly. For a decided instance return one isolated vertex or $K_5$, respectively for yes or no, with budget zero.

Apply Jansen and W{\l}odarczyk~\cite[Proposition~4.16]{jw}. In polynomial time this either correctly decides the input or gives a graph $G_0$, a budget $k_0\le k$ and an explicit decomposition of width $O(k^{36})$. If $\tau(G)\le k$, their guarantee gives $\tau(G_0)=\tau(G)-(k-k_0)\le k_0$. Conversely a solution of size at most $k_0$ lifts with $k-k_0$ additional vertices. Thus we may work with the reduced instance, writing $G,k$ again for its graph and budget. Cap its budget by its order and settle trivial cases again. The maximum bag size is polynomial in the original parameter.

Apply \cref{lem:shared,lem:thin}. For each retained component $D$ let $P_D,U_D$ be its original neighbors in $P,U$, respectively. Try all $A\subseteq U_D$ of size at most two. Let $H_{D,A}=D[P_D\cup A]$, with contact set $P_D\cup A$. Retain the choice if and only if $H_{D,A}$ is planar.
This is an ordinary planarity test. For every original solution the choice $A=U_D\setminus S$ is retained, since $V(D)\cup P_D$ is connected off $U$ and we can apply both properties of \cref{lem:shared}. This works before making any private deletions in $D$.

Compute the data of \cref{lem:piece} for every retained choice independently. Store the choice lists, contact maps, $G[Z]$, the neighbor lists and the budget. There are polynomially many components and choices in the original parameter. The total bit length is polynomial in it, using consecutive indices for the objects actually stored.

Consider the following verifier on this description. Guess the deleted subset of $Z$ and one retained choice per component. Require $A$ to \emph{contain} all surviving members of $U_D$. Guess a subset of the selectable private names in each chosen assembly. Require that all deletions together cost at most $k$. Erase the deleted names, keeping the masks consistent across all occurrences, and test the resulting assembly with the surviving edges of $G[Z]$ by \cref{lem:static}. Accept exactly for planarity. These tests define a fixed language in $\NP$ on finite descriptions. We can reject malformed indices and use the same polynomial-size linear systems on any syntactically valid tables. The verifier need not recognize which tables arise from drawings.

For completeness, start with a solution in $G$, restrict it to the retained graph and choose the indicated initial sets $A$. Replace the pieces successively using the third property of \cref{lem:piece}. Additional shared deletions can only remove neighbors from the required sets. This is why containment suffices in the verifier. The total cost never increases. Conversely an accepting choice covers every surviving incidence from $D$ to $Z$. Extra members of $A$ are already deleted. Apply the second property of \cref{lem:piece} successively at these fixed masks. This produces a solution in the retained graph at no extra cost. Restore all omissions by \cref{lem:thin}.

Finally reduce this fixed $\NP$ language to \textsc{Vertex Cover} by its NP-completeness~\cite{karp}. Cap the cover budget by the order of the resulting simple graph. For each edge add three new vertices private to the edge and complete the five vertices to a clique. Keep the budget. Deleting a cover leaves cliques of order at most four meeting only at surviving original vertices, each clique containing at most one such vertex, so the graph is planar. Conversely any planarizing set must hit each five-clique. Replace every selected private vertex by an endpoint of its edge to get a cover of no larger size. This gives one ordinary instance of \vp. All transformations are deterministic polynomial-time operations on explicit encodings, and the last reduction has size polynomial in the stored description. Consecutive vertex identifiers and the capped budget give the asserted bit bound.
\end{proof}

\end{document}